\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.25in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Closed universes with non-negative pressures can have infinite lifetimes},pdfauthor={Sai Vemprala}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\Ric}{\mathrm{Ric}}
\newcommand{\eps}{\varepsilon}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\C}{\textup{(C)}}

\title{Closed universes with non-negative pressures\\
can have infinite lifetimes}
\author{Sai Vemprala}
\date{31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We give counterexamples to the closed-universe recollapse conjecture in the form stated by
Burnett. That conjecture says that a spacetime which has a Cauchy surface diffeomorphic to $S^3$
or to $S^1\times S^2$, and whose Einstein tensor satisfies the dominant-energy and
non-negative-pressures conditions, has a finite lifetime: the lengths of its timelike curves are
bounded above. Burnett proved it for spherically symmetric spacetimes and asked whether
counterexamples exist outside that class. They do. For each of the two topologies we construct a
smooth spacetime that satisfies both conditions with strict inequalities, its principal pressures
$p_i$ and energy density $\rho$ obeying $0<p_i<\rho$, and that contains a timelike geodesic of
infinite length. The spacetimes have two commuting Killing fields, and their metrics are explicit
up to two constants obtained by compactness. That a counterexample exists, for each topology, is
proved in Lean~4 over Mathlib, with the definitions of Lorentzian geometry of the ATLAS library.
The formal statements were fixed before the proofs were written, the Lean kernel accepts the
proofs with only the three standard axioms, and Section~\ref{sec:lean} sets the formal statements
beside Burnett's wording. The examples are extendible and involve no matter model, as Burnett's
statement allows; whether an inextendible counterexample exists is open. A second construction,
not machine-checked, is also described. The construction, its formalisation and this paper were
produced by AI systems under the author's direction and have not been refereed by a person; the
result rests on the Lean proof.
\end{abstract}

\section{Introduction}

\subsection{The conjecture}

The closed-universe recollapse conjecture, in the formulations of Barrow, Galloway and
Tipler~\cite{BGT}, says roughly that a spatially closed universe filled with ordinary matter
expands from an initial singularity to a maximal size and recollapses to a final singularity.
Burnett~\cite{Bur93,Bur95} isolated a weaker statement which refers neither to singularities nor
to a matter model:

\begin{quote}
\emph{Conjecture (Burnett).} In any spacetime that has a Cauchy surface diffeomorphic to $S^3$ or
to $S^1\times S^2$ and that satisfies the dominant-energy and non-negative-pressures conditions,
the lengths of timelike curves are bounded above.
\end{quote}

\noindent Here the two conditions are imposed on the Einstein tensor $G$: the first asks that
$G(t,u)\ge 0$ for all future-directed timelike vectors $t,u$, the second that $G(x,x)\ge 0$ for
all spacelike vectors $x$. The statement appears in the introduction of~\cite{Bur93} and again in
that of~\cite{Bur95}; the display above is a paraphrase. The restriction on the topology removes
examples such as flat tori, for which the conclusion plainly fails.\footnote{The name ``Burnett
conjecture'' is also used for an unrelated statement of the same author on high-frequency limits
of vacuum spacetimes~\cite{BurHF}. This paper concerns only the statement displayed above.} Following~\cite{Bur95}, we say that a spacetime has a
\emph{finite lifetime} when the lengths of its timelike curves are bounded above, and an
\emph{infinite lifetime} otherwise; the conjecture says that the closed universes it describes
have finite lifetimes.

Burnett proved the statement for spherically symmetric spacetimes: for the Tolman spacetimes with
$S^3$ Cauchy surfaces in~\cite{Bur93}, for the massless scalar field in~\cite{Bur94}, and for all
spherically symmetric spacetimes with a compact Cauchy surface in~\cite{Bur95}, where every
timelike curve is shown to have length at most $10\max_\Sigma 2m$, with $m$ the mass function on a
Cauchy surface $\Sigma$. For the spatially homogeneous models of Bianchi type~IX the recollapse
was proved by Lin and Wald~\cite{LW89,LW90}. Some condition on the pressures is needed: Barrow,
Galloway and Tipler~\cite{BGT} construct an ever-expanding Friedmann universe with $S^3$ slices
whose matter satisfies the strong, weak and dominant energy conditions, and Calogero and
Heinzle~\cite{CH10} show that an open set of locally rotationally symmetric models of Bianchi
type~IX, with anisotropic matter satisfying the strong and dominant energy conditions, expands
for all time. In the models of~\cite{CH10} the average of the principal pressures is negative, so
the non-negative-pressures condition fails and Burnett's statement does not apply to them; in the
examples of the present paper that condition holds with strict inequality. The introduction of the paper of Fajman and
Kraft~\cite{FK} reviews the family of recollapse conjectures and the classes in which they are
known; Burnett's statement is their Conjecture~4. In the last section of~\cite{Bur95} Burnett asks
whether counterexamples to his statement are to be found outside spherical symmetry.

Two recent preprints of Maeda~\cite{Maeda1,Maeda2} sharpen the constant in Burnett's spherically
symmetric theorem: the least admissible coefficient in place of $10$ is reported there to lie
between about $3.789$ and $\pi\sqrt{3/2}\approx 3.848$. Both stay inside spherical symmetry and
say explicitly that they make no statement about spacetimes without that symmetry.

\subsection{The result}

\begin{theorem}\label{thm:main}
Let $\Sigma$ be $S^3$ or $S^1\times S^2$. There are a connected open subset $\cM$ of
$\R\times\Sigma$ containing $\Sigma_0=\{0\}\times\Sigma$ and a smooth Lorentzian metric $g$ on
$\cM$, time-oriented by the coordinate vector field of the first factor, such that:
\begin{enumerate}
\item $\Sigma_0$ is a smooth, compact, embedded spacelike hypersurface, and every inextendible
future-directed timelike curve in $\cM$ meets $\Sigma_0$ exactly once;
\item the Einstein tensor $G$ of $g$ satisfies $G(t,u)\ge 0$ for all future-directed timelike
vectors $t,u$ and $G(x,x)\ge 0$ for all spacelike vectors $x$, at every point of $\cM$;
\item for every real $L$ there is a smooth future-directed timelike curve segment in $\cM$ of
length greater than $L$.
\end{enumerate}
\end{theorem}

So these spacetimes have infinite lifetimes, and Burnett's statement, as we read it, fails for
both topologies; Section~\ref{sec:status-intro}
says what supports this claim. The proof given below yields more: the
inequalities in~(2) are strict, $G$ is diagonal in an orthonormal frame with energy density
$\rho$ and principal pressures $p_1,p_2,p_3$ satisfying $0<p_i<\rho$, the metric has two commuting
spacelike Killing fields, and a single timelike curve, which is a geodesic, has infinite length
(Theorem~\ref{thm:length} and Section~\ref{sec:remarks}).

\subsection{The status of the evidence}\label{sec:status-intro}

This paper is not an ordinary one, and the reader should know exactly what supports each part.

\begin{itemize}
\item Formal counterparts of Theorem~\ref{thm:main} for the two topologies (the statements
\lean{Target\_S3} and \lean{Target\_S1xS2} of Section~\ref{sec:lean}) have been proved in Lean~4
and are accepted by the Lean kernel. The statements were written, and their files frozen, before
the proofs existed. This is the only part of the paper that is machine-checked, and it is
machine-checked against the statements as written.
\item Whether those formal statements say what Burnett's conjecture says is a matter of reading
definitions. That reading has been done by two AI systems and by no person. The differences we
are aware of are listed in Section~\ref{sec:mismatch}.
\item Sections~\ref{sec:toric}--\ref{sec:length} present the construction used in the Lean proof
in ordinary mathematical language. They were written by an AI system from the Lean files. The
formulas in them were recomputed independently in exact rational arithmetic
(Section~\ref{sec:recompute}). No person has read these sections for correctness.
\item Section~\ref{sec:second} describes a different construction, found first, which has been
examined by AI referees and by numerical recomputation only.
\end{itemize}

\noindent Nothing in this paper has been refereed by a person.

\subsection{What is not claimed}

The spacetimes of Theorem~\ref{thm:main} are extendible (Remark~\ref{rem:extend}). Burnett's
statement imposes no inextendibility or maximality, and his discussion in~\cite{Bur93} treats
extendible spacetimes as members of the class; but a reader who regards inextendibility as part of
the intended meaning should read Theorem~\ref{thm:main} as leaving that version open. No matter
model is involved: the conditions are imposed on the Einstein tensor, as in the conjecture, and
the stress tensor of the examples is not that of any standard matter field. We make no claim about
the formulations of Barrow, Galloway and Tipler~\cite{BGT}, which speak of initial and final
singularities and of maximal hypersurfaces (see~\cite[Section~1.1]{FK}), nor about any version
restricted to maximal developments of initial data for a given matter model.

\subsection{The idea}

The metrics have the form
\[
 g=e^{2a}(-dT^2+dX^2)+e^{Z+2d}\,dy^2+e^{Z-2d}\,dz^2
\]
with $a,Z,d$ functions of $(T,X)$ and $y,z$ angles on two circles. The manifold is the union of a
thin slab $|T|<\delta$ around the initial surface and a cone $0<T<1$, $|X|<1-T$ which narrows onto
the worldline $X=0$. In the cone the three functions are self-similar: they are
logarithms of powers of $1-T$ plus functions of the ratio $r=X/(1-T)$. The conformal factor
$e^{2a}$ grows like $(1-T)^{-2\cdot 10^{8}}$, so the worldline $X=0$ has infinite length although
$T$ stays below~$1$; the orbit area $e^{Z}$ grows, while one of the two circles shrinks.
Heuristically, in terms of the proper time $s$ of that worldline the meridian direction expands
like $s^{1+\nu}$ with $\nu=1/(10^8-1)$, slightly faster than linearly, which gives the observer
an event horizon in that direction; the two circles need no horizon because they are closed, and
their radii behave approximately like $s^{1.005\cdot10^{-4}}$ and $s^{-0.995\cdot10^{-4}}$. Along
the worldline the metric is therefore close, up to constant factors in the coordinates, to the
flat metric $-ds^2+s^2dX^2+dy^2+dz^2$. In spherical symmetry Burnett's theorem excludes any
arrangement of this kind. The places where the circles collapse, which are needed to close the surface
up to a sphere or to $S^1\times S^2$, lie in the slab outside the cone. There the metric is
conformal to a static product with conformal factor $e^{2H(T)}$, and it only has to exist for the
short time $\delta$: every timelike curve that reaches a point of the cone has come from the
part $|X|<1$ of the initial surface through the cone, so nothing that happens near the axes can
reach the long-lived observer.

\section{Conventions}\label{sec:conv}

Metrics have signature $(-,+,+,+)$. For a connection $\nabla$ the curvature is
$R(u,v)w=\nabla_u\nabla_v w-\nabla_v\nabla_u w-\nabla_{[u,v]}w$, the Ricci tensor is
$\Ric(v,w)=\operatorname{tr}(z\mapsto R(z,v)w)$, the scalar curvature $R$ is its metric trace, and
$G=\Ric-\tfrac12 R\,g$. With these conventions round spheres have positive Ricci curvature; they
agree with those of~\cite{Wald}, which Burnett uses.

A \emph{spacetime} is a connected smooth four-manifold with a smooth Lorentzian metric and a time
orientation, here always given by a smooth timelike vector field. A vector $v$ is
\emph{future-directed timelike} if $g(v,v)<0$ and $g(v,\partial)<0$ for the orienting field
$\partial$. A \emph{timelike curve} is a continuous, piecewise smooth curve all of whose
(one-sided) velocities are future-directed timelike; its \emph{length} is $\int\sqrt{-g(\gamma',
\gamma')}$. A curve defined on an open interval is \emph{inextendible} if it has no limit in the
manifold at either end of the interval.

\begin{definition}\label{def:cauchy}
A subset of a spacetime is a \emph{Cauchy surface} if every inextendible timelike curve meets it
exactly once.
\end{definition}

This is the definition of O'Neill~\cite[Definition~14.28]{ONeill}; by~\cite[Lemma~14.29]{ONeill}
such a set is a closed achronal topological hypersurface met by every inextendible causal curve,
so that the definition agrees with the one through domains of dependence used
in~\cite{Wald,HE}. We use Definition~\ref{def:cauchy} because it is the one available in the
library on which the formalisation rests; see Remark~\ref{rem:causal} and
Section~\ref{sec:mismatch}.

\begin{definition}\label{def:energy}
A spacetime satisfies the \emph{dominant-energy condition} if $G(t,u)\ge0$ for all future-directed
timelike $t,u$ at every point, and the \emph{non-negative-pressures condition} if $G(x,x)\ge0$ for
all spacelike $x$ at every point.
\end{definition}

By continuity the first condition is the same whether $t,u$ range over future-directed timelike or
future-directed causal vectors.

\section{Metrics with a two-torus of symmetries}\label{sec:toric}

Let $a,Z,d$ be smooth functions on an open set $\Omega\subset\R^2$ with coordinates $(T,X)$, and
consider on $\Omega\times\R^2$, with coordinates $(T,X,y,z)$, the metric
\begin{equation}\label{eq:metric}
 g=e^{2a}(-dT^2+dX^2)+e^{Z+2d}\,dy^2+e^{Z-2d}\,dz^2 ,
\end{equation}
time-oriented by $\partial_T$. Put $E=e^{2a}$ and $n_\pm=\partial_T\pm\partial_X$; these are
future-directed null vectors with $g(n_+,n_-)=-2E$. Subscripts $T,X$ denote partial derivatives.
For $s=\pm1$ define
\begin{align}
 U(s)&=-(Z_{TT}+2sZ_{TX}+Z_{XX})+2(a_T+sa_X)(Z_T+sZ_X) \notag\\
     &\qquad -\tfrac12(Z_T+sZ_X)^2-2(d_T+sd_X)^2, \label{eq:U}\\
 M&=Z_{TT}-Z_{XX}+Z_T^2-Z_X^2, \label{eq:M}\\
 P&=a_{XX}-a_{TT}+\tfrac12(Z_{XX}-Z_{TT})+\tfrac14(Z_X^2-Z_T^2)+d_X^2-d_T^2, \label{eq:P}\\
 J&=d_{TT}-d_{XX}+Z_Td_T-Z_Xd_X, \label{eq:J}
\end{align}
and write $U_\pm=U(\pm1)$.

\begin{proposition}\label{prop:einstein}
For the metric~\eqref{eq:metric},
\[
 G(n_\pm,n_\pm)=U_\pm,\qquad G(n_+,n_-)=M,
\]
\[
 G(\partial_y,\partial_y)=e^{Z+2d-2a}(P+J),\qquad
 G(\partial_z,\partial_z)=e^{Z-2d-2a}(P-J),
\]
and $G(n_\pm,\partial_y)=G(n_\pm,\partial_z)=G(\partial_y,\partial_z)=0$.
\end{proposition}

\begin{proof}
Write $q=e^{2a}(-dT^2+dX^2)$, $\varphi_1=Z/2+d$, $\varphi_2=Z/2-d$, so that
$g=q+e^{2\varphi_1}dy^2+e^{2\varphi_2}dz^2$. For such a metric the only Christoffel symbols beyond
those of $q$ are $\Gamma^i_{Ai}=\partial_A\varphi_i$ and $\Gamma^A_{ii}=-e^{2\varphi_i}
q^{AB}\partial_B\varphi_i$, and contraction gives, for vectors $V,W$ tangent to $\Omega$,
\begin{align*}
 \Ric(V,W)&=\Ric_q(V,W)-\sum_{i}\bigl(\nabla^2\varphi_i(V,W)+(V\varphi_i)(W\varphi_i)\bigr),\\
 e^{-2\varphi_i}\Ric(\partial_i,\partial_i)&=-\Delta\varphi_i-\langle d\varphi_i,dZ\rangle ,
\end{align*}
with vanishing mixed components, where $\nabla^2$, $\Delta$ and $\langle\ ,\ \rangle$ are the
Hessian, the wave operator and the inner product of $q$. For the conformally flat metric $q$ one
has $\nabla_{n_\pm}n_\pm=2(n_\pm a)\,n_\pm$ and $\nabla_{n_+}n_-=0$, so that
$\nabla^2\varphi(n_\pm,n_\pm)=n_\pm n_\pm\varphi-2(n_\pm a)(n_\pm\varphi)$ and
$\nabla^2\varphi(n_+,n_-)=\varphi_{TT}-\varphi_{XX}$; moreover $\Ric_q=Kq$ with
$K=e^{-2a}(a_{TT}-a_{XX})$, and $e^{2a}\Delta\varphi=\varphi_{XX}-\varphi_{TT}$. Since $n_\pm$
are null, $G(n_\pm,n_\pm)=\Ric(n_\pm,n_\pm)$, and using
$\sum_i(n\varphi_i)^2=\tfrac12(nZ)^2+2(nd)^2$ one obtains~\eqref{eq:U}. Writing
$\varrho_i=e^{-2\varphi_i}\Ric(\partial_i,\partial_i)$, the scalar curvature is
$R=-\Ric(n_+,n_-)/E+\varrho_1+\varrho_2$, hence $G(n_+,n_-)=E(\varrho_1+\varrho_2)$, which
is~\eqref{eq:M}, and $E\,e^{-2\varphi_i}G(\partial_i,\partial_i)=\tfrac12E(\varrho_i-\varrho_j)
+\tfrac12\Ric(n_+,n_-)$ for $\{i,j\}=\{1,2\}$. Substituting
\[
 \Ric(n_+,n_-)=2(a_{XX}-a_{TT})+(Z_{XX}-Z_{TT})+\tfrac12(Z_X^2-Z_T^2)+2(d_X^2-d_T^2)
\]
and $\tfrac12E(\varrho_1-\varrho_2)=J$ gives the last two formulas.
\end{proof}

The formulas of Proposition~\ref{prop:einstein} are used in the Lean development for every chart;
independently of that, they were compared with the general coordinate expression of the Riemann
tensor in exact arithmetic (Section~\ref{sec:recompute}).

\begin{lemma}\label{lem:frame}
At a point where $U_+>0$ and $U_->0$ put $c=(U_-/U_+)^{1/4}$ and
\[
 e_0=\frac{c\,n_++c^{-1}n_-}{2\sqrt E},\quad
 e_1=\frac{c\,n_+-c^{-1}n_-}{2\sqrt E},\quad
 e_2=e^{-(Z+2d)/2}\partial_y,\quad
 e_3=e^{-(Z-2d)/2}\partial_z .
\]
Then $(e_0,e_1,e_2,e_3)$ is an orthonormal frame with $e_0$ future-directed timelike, and in it
$G$ is diagonal with entries
\begin{equation}\label{eq:rho}
 \rho=\frac{\sqrt{U_+U_-}+M}{2E},\qquad
 p_1=\frac{\sqrt{U_+U_-}-M}{2E},\qquad
 p_2=\frac{P+J}{E},\qquad p_3=\frac{P-J}{E}.
\end{equation}
\end{lemma}

\begin{proof}
From $g(n_\pm,n_\pm)=0$ and $g(n_+,n_-)=-2E$ one gets $g(e_0,e_0)=-1$, $g(e_1,e_1)=1$,
$g(e_0,e_1)=0$. By Proposition~\ref{prop:einstein}, $4E\,G(e_0,e_0)=c^2U_++c^{-2}U_-+2M$ and
$c^2U_+=c^{-2}U_-=\sqrt{U_+U_-}$; the other entries are computed in the same way, and
$4E\,G(e_0,e_1)=c^2U_+-c^{-2}U_-=0$.
\end{proof}

We say that condition \C{} holds at a point if
\begin{equation}\label{eq:C}
 U_+>0,\quad U_->0,\quad 0<M<\sqrt{U_+U_-},\quad |J|<P,\quad
 P+|J|<\tfrac12\bigl(\sqrt{U_+U_-}+M\bigr).
\end{equation}
In the notation of~\eqref{eq:rho}, and given $U_\pm>0$, condition~\C{} says exactly that
$0<p_i<\rho$ for $i=1,2,3$.

\begin{lemma}\label{lem:algebra}
If \C{} holds at a point, then at that point $G(x,x)>0$ for every non-zero vector $x$, and
$G(t,u)>0$ for all future-directed timelike vectors $t,u$.
\end{lemma}

\begin{proof}
In the frame of Lemma~\ref{lem:frame}, $G(x,x)=\rho(x^0)^2+\sum_ip_i(x^i)^2>0$. If $t,u$ are
future-directed timelike then $t^0>|\vec t\,|$ and $u^0>|\vec u\,|$ for their spatial parts, so
$G(t,u)=\rho\,t^0u^0+\sum_ip_it^iu^i\ge(\rho-\max_ip_i)\,t^0u^0>0$.
\end{proof}

\begin{lemma}\label{lem:bound}
If there is a number $b$ with $0<M<b<\min(U_+,U_-)$, $|J|<P$ and $2(P+|J|)<b+M$, then \C{} holds.
\end{lemma}

\begin{proof}
$\sqrt{U_+U_-}>b$.
\end{proof}

\begin{remark}\label{rem:sec}
Under \C{} the weak and strong energy conditions hold as well, since $\rho>0$, $\rho+p_i>0$ and
$\rho+\sum_ip_i>0$ \cite[Section~4.3]{HE}. In particular the timelike convergence condition
$\Ric(t,t)\ge0$ holds.
\end{remark}

\begin{remark}
The formal statement corresponding to Lemma~\ref{lem:algebra} (\lean{Target\_algebra} in
Section~\ref{sec:lean}) is phrased in the null frame $(n_+,n_-,e_2,e_3)$ and asserts the
non-strict inequalities; its Lean proof uses the inequality of arithmetic and geometric means and
the Cauchy--Schwarz inequality rather than the frame of Lemma~\ref{lem:frame}.
\end{remark}

\section{The spacetimes}\label{sec:construction}

\subsection{Cut-off functions}

Let $\psi(x)=e^{-1/x}$ for $x>0$ and $\psi(x)=0$ for $x\le0$, and let
$\chi(x)=\psi(x)/(\psi(x)+\psi(1-x))$, a smooth function with values in $[0,1]$, equal to $0$ for
$x\le0$ and to $1$ for $x\ge1$. Define
\[
 \theta(x)=\chi(102-100x^2),\qquad \sigma(x)=\int_0^x\theta,\qquad m=\sigma\bigl(\tfrac{101}{100}\bigr).
\]
Then $\theta$ is smooth and even, $0\le\theta\le1$, $\theta=1$ on $|x|\le1.004$ and $\theta=0$ on
$|x|\ge1.01$. The function $\sigma$ is smooth, odd and non-decreasing, $\sigma(x)=x$ for
$|x|\le1.004$, $\sigma(x)=m$ for $x\ge1.01$, and $1.004<m<1.01$ (numerically $m\approx1.0075$).

Fix a number $\Lambda\ge2$ with $|\theta'|\le\Lambda$ everywhere (numerically
$\sup|\theta'|\approx403$), and put
\[
 f(w)=\Lambda\,\sigma(w/\Lambda),\qquad B=\Lambda m,\qquad D=2\Lambda+3 .
\]
Then $f$ is smooth, $f(w)>0$ for $w>0$, $f(w)=w$ for $0\le w\le1$, $f(w)=B$ for $w\ge2\Lambda$,
and $|f''|\le f$ on $w>0$: indeed $f''(w)=\theta'(w/\Lambda)/\Lambda$ has absolute value at
most~$1$ and vanishes unless $w>1.004\,\Lambda$, where $f\ge\Lambda\sigma(1)=\Lambda\ge 2$. We
write $\kappa=-f''/f$, so that $|\kappa|\le1$.

\subsection{The surfaces and their coordinates}

Let $\eps=-1$ for $\Sigma=S^3$ and $\eps=+1$ for $\Sigma=S^1\times S^2$. In both cases a point of
$\Sigma$ is described by a height $h\in[-1,1]$ and two vectors $Y,W\in\R^2$:
\begin{align*}
 S^3&=\{(Y,W)\in\R^2\times\R^2:\ |Y|^2+|W|^2=1\}, & h&=|Y|^2-|W|^2;\\
 S^1\times S^2&=\{(W,(h,Y))\in\R^2\times(\R\times\R^2):\ |W|=1,\ h^2+|Y|^2=1\}.
\end{align*}
The torus $S^1\times S^1$ acts on $\Sigma$ by rotating $Y$ and $W$. On the regular set
$\Sigma^\circ=\{|h|<1\}$ both vectors are non-zero, and we let $y$ and $z$ be the polar angles of
$Y$ and $W$. The complement of $\Sigma^\circ$ consists of two circles, the \emph{axes}
$\{h=-1\}$, where $Y=0$, and $\{h=1\}$, where $W=0$ if $\eps=-1$ and $Y=0$ if $\eps=+1$.

The \emph{meridian coordinate} is the function on $\Sigma$
\[
 X=\frac Dm\Bigl(\sigma\bigl(\sqrt{1+h}\bigr)-\sigma\bigl(\sqrt{1-h}\bigr)\Bigr).
\]
It is continuous with values in $[-D,D]$, equals $\pm D$ exactly on the axes $h=\pm1$, and on
$(-1,1)$ it is a smooth function of $h$ with positive derivative, because at least one of
$\sqrt{1\pm h}$ is at most~$1$, where $\theta=1$. Hence $(X,y,z)$ are coordinates on
$\Sigma^\circ$, with $X\in(-D,D)$ and $y,z$ defined modulo $2\pi$. For $h<-\tfrac12$ one has
$D+X=(D/m)\sqrt{1+h}$, so that
\[
 \xi=(D+X)\frac{Y}{|Y|}=
 \begin{cases}\dfrac{\sqrt2\,D}{m}\,Y & (\eps=-1),\\[2mm]
 \dfrac{D}{m\sqrt{1-h}}\,Y & (\eps=+1),\end{cases}
\]
extends smoothly across the axis $h=-1$, and $(\xi,z)$ are coordinates on a neighbourhood of that
axis in which $(D+X,y)$ are the polar coordinates of $\xi\in\R^2$. The axis $h=1$ is treated in
the same way after replacing $h$ by $-h$, and also exchanging the roles of $Y$ and $W$ when
$\eps=-1$: there $\xi'=(D-X)\,Y/|Y|$ if $\eps=+1$ and $\xi'=(D-X)\,W/|W|$ if $\eps=-1$.

\subsection{The manifold}

Let $T$ be the coordinate on the first factor of $\R\times\Sigma$, and regard $X,y,z$ as functions
on $\R\times\Sigma^\circ$. For a number $\delta\in(0,\tfrac1{2500}]$ to be fixed in
Lemma~\ref{lem:uniform}, put
\[
 \cM=\{|T|<\delta\}\ \cup\ \{0<T<1,\ |X|<1-T\}\ \subset\ \R\times\Sigma .
\]
This is an open set containing $\Sigma_0=\{0\}\times\Sigma$, and it is connected because every
point of $\cM$ is joined to $\Sigma_0$ by the segment obtained by scaling $T$. We call
$\{|T|<\delta\}$ the \emph{slab} and $\{0<T<1,\ |X|<1-T\}$ the \emph{cone}. The cone lies in
$\{|X|<1\}$, far from the axes, since $D\ge7$.

\subsection{The cone fields}

Let
\[
 A(r)=\frac{132}{125}\,r^2-\frac{121}{500}\,r^4 .
\]
For $T<1$ and real $u$ put $\tau=1-T$, $r=u/\tau$ and
\begin{equation}\label{eq:cone}
 a^\circ=-10^8\log\tau+10^8A(r),\qquad
 Z^\circ=-100\log\tau,\qquad
 d^\circ=-10^4\log\tau-11000\,r^2 .
\end{equation}

\subsection{The blended fields}

Let $H(T)=50\,T-1250\,T^2$. In the slab the cone fields are joined to the triple $(H,2H,0)$ as
follows. For $p\in\{a^\circ,Z^\circ,d^\circ\}$ let $j_p=1,2,0$ respectively, and for $T<1$ and
$|X|<D$ define
\begin{equation}\label{eq:blend}
 \widehat p(T,X)=\bigl(1-\theta(X)\bigr)\bigl(p(0,\sigma(X))+j_pH(T)\bigr)
 +\theta(X)\,p\bigl(T,\sigma(X)\bigr)+\tfrac12T^2C_p(X),
\end{equation}
where $C_{Z^\circ}=0$ and, with all derivatives of the cone fields evaluated at
$(T,u)=(0,\sigma(X))$,
\begin{align}
 C_{a^\circ}&=(\theta^2-\theta)\bigl(a^\circ_{uu}+(d^\circ_u)^2-(d^\circ_T)^2\bigr)
              +\theta'\,a^\circ_u, \label{eq:Ca}\\
 C_{d^\circ}&=(\theta^2-\theta)\,d^\circ_{uu}+\theta'\,d^\circ_u . \label{eq:Cd}
\end{align}
These are smooth functions. Where $\theta(X)=1$ on a neighbourhood, $\widehat p(T,X)=p(T,X)$;
where $\theta(X)=0$ on a neighbourhood, $\widehat p(T,X)=p(0,\pm m)+j_pH(T)$. The purpose of the
terms $C_p$ is explained by Lemma~\ref{lem:slice}.

\subsection{The metric}

Put $a_*=10^8A(m)$ and $d_*=-11000\,m^2$; these are the values of $a^\circ$ and $d^\circ$ at
$(0,\pm m)$. With $\ell_\pm=\log f(D\pm X)$ define, on the part of $\cM$ over $\Sigma^\circ$,
\begin{equation}\label{eq:final}
\begin{aligned}
 a&=\widehat{a^\circ}-a_*,\\
 Z&=\widehat{Z^\circ}+\ell_++\ell_-,\\
 d&=\widehat{d^\circ}-d_*-\tfrac{1+\eps}{2}\log B+\tfrac12(\ell_++\eps\,\ell_-),
\end{aligned}
\end{equation}
and let $g$ be the metric~\eqref{eq:metric} with these functions, time-oriented by $\partial_T$.
Thus
\begin{equation}\label{eq:radii}
 e^{Z+2d}=e^{\widehat{Z^\circ}+2(\widehat{d^\circ}-d_*)}\,
          \frac{f(D+X)^2f(D-X)^{1+\eps}}{B^{1+\eps}},\qquad
 e^{Z-2d}=e^{\widehat{Z^\circ}-2(\widehat{d^\circ}-d_*)}\,f(D-X)^{1-\eps}B^{1+\eps}.
\end{equation}

\begin{proposition}\label{prop:regimes}
\begin{enumerate}
\item On $|X|\le1.004$, and in particular on the whole cone,
\[
 g=e^{2(a^\circ-a_*)}(-dT^2+dX^2)+B^2e^{Z^\circ}\bigl(e^{2(d^\circ-d_*)}dy^2
   +e^{-2(d^\circ-d_*)}dz^2\bigr),
\]
with $a^\circ,Z^\circ,d^\circ$ evaluated at $(T,X)$.
\item On $|X|\ge1.01$ (which lies in the slab),
\[
 g=e^{2H(T)}\bigl(-dT^2+dX^2+\varrho_y(X)^2dy^2+\varrho_z(X)^2dz^2\bigr),
\]
where $(\varrho_y,\varrho_z)=(f(D+X)f(D-X)/B,\ B)$ if $\eps=+1$ and
$(\varrho_y,\varrho_z)=(f(D+X),\ f(D-X))$ if $\eps=-1$. Thus for $X\le-1.01$ one has
$(\varrho_y,\varrho_z)=(f(D+X),B)$, and for $X\ge1.01$ one has
$(\varrho_y,\varrho_z)=(f(D-X),B)$ if $\eps=+1$ and $(B,f(D-X))$ if $\eps=-1$. For
$1.01\le|X|\le2$ both radii equal $B$.
\item The metric $g$ extends smoothly to the axes, and defines a smooth Lorentzian metric on
$\cM$. Near the axis $h=-1$, in the coordinates $(T,\xi,\zeta)$ with $\zeta=Bz$,
\[
 g=e^{2H(T)}\bigl(-dT^2+d\xi_1^2+d\xi_2^2+d\zeta^2\bigr)\qquad(|\xi|<1),
\]
and the same holds near the axis $h=1$ with $\xi'$ in place of $\xi$ and, when $\eps=-1$, with
$\zeta=By$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For $|X|\le1.004$ we have $\theta=1$, $\theta'=0$ and $\sigma(X)=X$ near $X$, so
$\widehat p=p$ for the three fields; and $D\pm X\ge2\Lambda$, so $f(D\pm X)=B$
and~\eqref{eq:radii} gives the factors $B^2$.
(2) For $|X|\ge1.01$ we have $\theta=0$ near $X$ and $\sigma(X)=\pm m$; since $A$ and $r^2$ are
even, $\widehat{a^\circ}=a_*+H$, $\widehat{Z^\circ}=2H$, $\widehat{d^\circ}=d_*$, and the radii
follow from~\eqref{eq:radii} and $f(w)=B$ for $w\ge2\Lambda$.
(3) If $D+X<1$ then $f(D+X)=D+X$ and $D-X>2\Lambda$, so by~(2) the metric is
$e^{2H}(-dT^2+dX^2+(D+X)^2dy^2+B^2dz^2)$, which is the displayed expression in the coordinates
$\xi=(D+X)(\cos y,\sin y)$, $\zeta=Bz$; the right-hand side is smooth across $\xi=0$. The other
axis is the same with $D-X$ in place of $D+X$. Away from the axes all the functions involved are
smooth, since $f(D\pm X)>0$ for $|X|<D$ and $|\sigma|<1.01$.
\end{proof}

In particular the first circle collapses on both axes when $\eps=+1$, and the two circles collapse
on different axes when $\eps=-1$; this is the usual way of closing $[-D,D]\times S^1\times S^1$ up
to $S^2\times S^1$ and to $S^3$. The vector fields $\partial_y,\partial_z$ generate the torus
action and are Killing fields of $g$.

\section{The energy conditions}\label{sec:energy}

By Lemma~\ref{lem:algebra} it suffices to verify \C{} at every point of $\cM$, in the coordinates
$(T,X,y,z)$ over $\Sigma^\circ$ and in the coordinates $(T,\xi_1,\xi_2,\zeta)$ on the axes; in the
latter the metric has the form~\eqref{eq:metric} with $\xi_1$ in the role of $X$.

\begin{lemma}[cone]\label{lem:cone}
For the fields~\eqref{eq:cone}, with $\lambda=1/\tau$ and derivatives in $u$ in the role of $X$,
\begin{align*}
 M&=10100\,\lambda^2,\qquad P=11197450\,\lambda^2,\qquad
 J=(1032000-2266000\,r^2)\,\lambda^2,\\
 U(s)&=\lambda^2\Bigl(-5100+2\cdot10^{10}\bigl(1+(r+s)A'(r)\bigr)
        -2\cdot10^{8}\bigl(1-\tfrac{11}5r^2-\tfrac{11}5sr\bigr)^2\Bigr).
\end{align*}
If $|r|\le1.01$ then $U(\pm1)>3\cdot10^9\lambda^2$ and $|J|<1.3\cdot10^6\lambda^2$, and \C{} holds.
\end{lemma}

\begin{proof}
Since $\partial_T\tau=-1$, $\partial_Tr=r\lambda$ and $\partial_ur=\lambda$,
\begin{align*}
 a^\circ_T&=10^8\lambda(1+rA'), & a^\circ_u&=10^8\lambda A',\\
 a^\circ_{TT}&=10^8\lambda^2(1+2rA'+r^2A''), & a^\circ_{uu}&=10^8\lambda^2A'',\\
 Z^\circ_T&=100\lambda,\quad Z^\circ_{TT}=100\lambda^2, & Z^\circ_u&=0,\\
 d^\circ_T&=10^4\lambda(1-\tfrac{11}5r^2), & d^\circ_u&=-22000\,r\lambda,\\
 d^\circ_{TT}&=10^4\lambda^2(1-\tfrac{33}5r^2), & d^\circ_{uu}&=-22000\,\lambda^2 .
\end{align*}
Then $M=Z^\circ_{TT}+(Z^\circ_T)^2=10100\lambda^2$, and $J=d^\circ_{TT}-d^\circ_{uu}+
Z^\circ_Td^\circ_T$ gives the stated value. In
$P=a^\circ_{uu}-a^\circ_{TT}-\tfrac12Z^\circ_{TT}-\tfrac14(Z^\circ_T)^2+(d^\circ_u)^2
-(d^\circ_T)^2$ the terms of order $10^8$ are $10^8\lambda^2$ times
\[
 (1-r^2)A''-2rA'-1+\tfrac{121}{25}r^2-\bigl(1-\tfrac{11}5r^2\bigr)^2 ,
\]
and with $A'=\tfrac{264}{125}r-\tfrac{121}{125}r^3$, $A''=\tfrac{264}{125}-\tfrac{363}{125}r^2$
this polynomial is the constant $\tfrac{14}{125}$; so $P=(11200000-2550)\lambda^2$. The quartic
$A$ was chosen for this cancellation. The formula for $U(s)$ follows from~\eqref{eq:U} and
$d^\circ_T+sd^\circ_u=10^4\lambda(1-\tfrac{11}5r^2-\tfrac{11}5sr)$.

For the bounds let $q=sr\in[-1.01,1.01]$; as $A'$ is odd, $(r+s)A'(r)=(q+1)A'(q)$. If $q\ge0$ or
$q\le-1$ this is non-negative. If $-1<q<0$ then $0<(q+1)|q|\le\tfrac14$ and
$|A'(q)|\le\tfrac{264}{125}|q|$, so $(q+1)A'(q)\ge-\tfrac{66}{125}$. Hence
$1+(r+s)A'(r)\ge\tfrac{47}{100}$. The quadratic $1-\tfrac{11}5q-\tfrac{11}5q^2$ takes values in
$[-3.47,1.55]$ on $[-1.01,1.01]$, so its square is at most $12.1$. Therefore
$U(s)\ge\lambda^2(-5100+9.4\cdot10^9-2.42\cdot10^9)>3\cdot10^9\lambda^2$, and
$|J|\le\lambda^2\max(1032000,\ 2266000\cdot1.0201-1032000)<1.3\cdot10^6\lambda^2$. Now apply
Lemma~\ref{lem:bound} with $b=3\cdot10^9\lambda^2$: $0<M<b<U(\pm1)$, $|J|<P$ and
$2(P+|J|)<2.5\cdot10^7\lambda^2<b+M$.
\end{proof}

\begin{lemma}[initial slice]\label{lem:slice}
At a point with $T=0$ and $|X|\le2$ write $\theta=\theta(X)$, and let
$U^c(s),M^c,P^c,J^c$ and $d^c_T,d^c_u$ be the quantities of Lemma~\ref{lem:cone} at
$(T,u)=(0,\sigma(X))$, where $\lambda=1$ and $r=\sigma(X)$. Then for the functions~\eqref{eq:final}
\begin{align*}
 M&=10100\,\theta+5000\,(1-\theta),\qquad
 P=\theta P^c+2500\,(1-\theta),\qquad J=\theta J^c,\\
 U(s)&=\theta\,U^c(s)+10000\,(1-\theta)+2\theta(1-\theta)\bigl(d^c_T+s\,d^c_u\bigr)^2 ,
\end{align*}
and \C{} holds.
\end{lemma}

\begin{proof}
For $|X|\le2$ the functions $\ell_\pm$ are constant, so $a,Z,d$ differ from the blended fields by
constants. From~\eqref{eq:blend}, $\widehat p(0,X)=p(0,\sigma(X))$, hence at $T=0$, since
$\sigma'=\theta$,
\begin{align*}
 \widehat p_X&=\theta\,p_u, & \widehat p_{XX}&=\theta^2p_{uu}+\theta'p_u,\\
 \widehat p_T&=\theta\,p_T+50\,j_p(1-\theta), &
 \widehat p_{TT}&=\theta\,p_{TT}-2500\,j_p(1-\theta)+C_p,
\end{align*}
with the derivatives of $p$ taken at $(0,\sigma(X))$. For $p=Z^\circ$ this gives
$\widehat Z_T=100$, $\widehat Z_X=\widehat Z_{TX}=\widehat Z_{XX}=0$ and
$\widehat Z_{TT}=100\,\theta-5000\,(1-\theta)$, whence the value of $M$. In~\eqref{eq:P} the terms
containing $\theta'$ and $\theta^2$ are
\[
 \theta^2a^\circ_{uu}+\theta'a^\circ_u-C_{a^\circ}+\theta^2\bigl((d^\circ_u)^2-(d^\circ_T)^2\bigr)
 =\theta\bigl(a^\circ_{uu}+(d^\circ_u)^2-(d^\circ_T)^2\bigr)
\]
by~\eqref{eq:Ca}, and the remaining terms are affine in $\theta$; collecting them gives
$P=\theta P^c+2500(1-\theta)$. Likewise~\eqref{eq:Cd} gives
$\widehat d_{TT}-\widehat d_{XX}=\theta(d^\circ_{TT}-d^\circ_{uu})$ and $J=\theta J^c$.
In~\eqref{eq:U} everything is affine in $\theta$ except the last term
$-2\theta^2(d^c_T+sd^c_u)^2$, which produces the stated excess over the interpolation.

Since $|\sigma|\le1.01$, Lemma~\ref{lem:cone} gives $U^c(s)>3\cdot10^9$ and $|J^c|<1.3\cdot10^6$.
Apply Lemma~\ref{lem:bound} with $b=10^8\theta+9000(1-\theta)$: then $0<M<b$;
$U(s)\ge3\cdot10^9\theta+10000(1-\theta)>b$; $|J|\le1.3\cdot10^6\theta<P$; and
$2(P+|J|)\le2.5\cdot10^7\theta+5000(1-\theta)<b+M$.
\end{proof}

\begin{lemma}[caps and axes]\label{lem:caps}
Let $|T|<\tfrac1{2500}$ and put $\eta=H'(T)=50-2500\,T\in(49,51)$.
\begin{enumerate}
\item At a point over $\Sigma^\circ$ with $|X|\ge1.01$, let $w$ be $D+X$ if $X<0$ and $D-X$ if
$X>0$, and $\kappa=-f''(w)/f(w)$. Then
\[
 U(\pm1)=5000+2\eta^2+\kappa,\quad M=4\eta^2-5000+\kappa,\quad
 P=5000-\eta^2-\tfrac12\kappa,\quad |J|=\tfrac12|\kappa| .
\]
\item On the axes, in the coordinates $(T,\xi_1,\xi_2,\zeta)$, the same formulas hold with
$\kappa=0$.
\end{enumerate}
In both cases \C{} holds.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:regimes}(2), near such a point $a=H(T)$, $Z=2H(T)+\ell+\mathrm{const}$
and $d=\pm\tfrac12\ell+\mathrm{const}$ with $\ell=\log f(w)$, the sign depending on which of the
two radii is $f(w)$ (for $1.01\le|X|\le2$ one has $\ell$ constant and $\kappa=0$). With
$v=\partial_X\ell$ one has $\partial_X^2\ell=-\kappa-v^2$, and~\eqref{eq:U}--\eqref{eq:J} give
\begin{align*}
 U(s)&=5000+\kappa+v^2+2\eta(2\eta+sv)-\tfrac12(2\eta+sv)^2-\tfrac12v^2=5000+2\eta^2+\kappa,\\
 M&=-5000+\kappa+v^2+4\eta^2-v^2,\qquad
 P=2500+\tfrac12(5000-\kappa-v^2)+\tfrac14(v^2-4\eta^2)+\tfrac14v^2,
\end{align*}
and $J=\pm\tfrac12(\kappa+v^2)\mp\tfrac12v^2$. Note that $v$, which is unbounded near the axes,
cancels. On the axes the metric is $e^{2H(T)}$ times the Minkowski metric, which is the case
$\ell=\mathrm{const}$. Since $\eta^2\in(2401,2601)$ and $|\kappa|\le1$, Lemma~\ref{lem:bound}
applies with $b=8000$: $0<M<5406<b<9801<U(\pm1)$, $|J|\le\tfrac12<P$ and
$2(P+|J|)<5202<b+M$.
\end{proof}

\begin{lemma}[uniform slab]\label{lem:uniform}
There is $\delta\in(0,\tfrac1{2500}]$ such that \C{} holds at every point with $|T|<\delta$ and
$|X|\le2$.
\end{lemma}

\begin{proof}
On $(-\tfrac12,\tfrac12)\times[-2,2]$ the functions $a,Z,d$ of $(T,X)$ are smooth, so the five
quantities in~\eqref{eq:C} are continuous and \C{} is an open condition. It holds on
$\{0\}\times[-2,2]$ by Lemma~\ref{lem:slice}, and $[-2,2]$ is compact.
\end{proof}

We fix $\delta$ as in Lemma~\ref{lem:uniform}. It is the second of the two constants, after
$\Lambda$, that the construction does not make explicit. (Outside the transition zone
$1.004<|X|<1.01$ the explicit Lemmas~\ref{lem:cone} and~\ref{lem:caps} already apply for
$|T|<\tfrac1{2500}$, so compactness is needed only there.)

\begin{proposition}\label{prop:energy}
Condition \C{} holds at every point of $\cM$. Consequently $G(x,x)>0$ for every non-zero tangent
vector $x$ and $G(t,u)>0$ for all future-directed timelike $t,u$; in particular $(\cM,g)$
satisfies the dominant-energy and non-negative-pressures conditions.
\end{proposition}

\begin{proof}
A point of the cone has $|X|<1-T<1$ and $|r|<1$, so Proposition~\ref{prop:regimes}(1) and
Lemma~\ref{lem:cone} apply (additive constants do not affect \C). A point of the slab has
$|T|<\delta\le\tfrac1{2500}$: if $|X|\le2$ use Lemma~\ref{lem:uniform}, and otherwise
Lemma~\ref{lem:caps}. Then apply Lemma~\ref{lem:algebra}.
\end{proof}

\section{The Cauchy surface}\label{sec:cauchy}

\begin{lemma}\label{lem:clock}
Let $v$ be a future-directed timelike vector at a point of $\cM$. Then $dT(v)>0$. If the point
lies over $\Sigma^\circ$ then $|dX(v)|<dT(v)$, and the components of $v$ in the coordinates
$(T,X,y,z)$ satisfy $|v^y|<e^{a-(Z+2d)/2}v^T$ and $|v^z|<e^{a-(Z-2d)/2}v^T$. At a point of the
domain $|\xi|<1$ of the coordinates $(T,\xi_1,\xi_2,\zeta)$ around an axis, the components in
these coordinates satisfy $|v^{\xi_i}|,|v^\zeta|<v^T$.
\end{lemma}

\begin{proof}
$g(v,v)<0$ reads $e^{2a}(v^X)^2+e^{Z+2d}(v^y)^2+e^{Z-2d}(v^z)^2<e^{2a}(v^T)^2$, and
$g(v,\partial_T)<0$ reads $v^T>0$. In the coordinates around an axis the metric is conformal to
the Minkowski metric, by Proposition~\ref{prop:regimes}(3).
\end{proof}

Consequently $T$ is strictly increasing along every timelike curve $\gamma$, and if $\gamma$
stays over $\Sigma^\circ$ on a parameter interval $[s_1,s_2]$ (for instance if
$|X\circ\gamma|<1$ there) then
\begin{equation}\label{eq:lip}
 |X(\gamma(s_2))-X(\gamma(s_1))|\le T(\gamma(s_2))-T(\gamma(s_1)).
\end{equation}

\begin{lemma}\label{lem:compact}
For $-\delta<\alpha\le\beta<\delta$ the set $\{\alpha\le T\le\beta\}$ is a compact subset of
$\cM$. For $c<1$ the set $K_c=\{T\ge0,\ T+|X|\le c\}$ is a compact subset of $\cM$.
\end{lemma}

\begin{proof}
The first set is $[\alpha,\beta]\times\Sigma$. The second is closed in $[0,c]\times\Sigma$, and it
lies in $\cM$: a point of it with $T\ge\delta$ has $|X|\le c-T<1-T$.
\end{proof}

\begin{lemma}\label{lem:notrap}
Let $\gamma$ be a timelike curve in $\cM$ defined on $[s_0,\infty)$ (or on $(-\infty,s_0]$), with
values in a compact subset $K$ of $\cM$ and such that $T\circ\gamma$ is bounded. Then $\gamma(s)$
converges in $\cM$ as $s\to\infty$ (as $s\to-\infty$).
\end{lemma}

\begin{proof}
$T\circ\gamma$ is monotone and bounded, hence convergent. By compactness $\gamma$ has a cluster
point $q\in K$. Take one of the coordinate systems of Lemma~\ref{lem:clock} around $q$ and a
neighbourhood $V$ of $q$ with compact closure in its domain. By Lemma~\ref{lem:clock} and the
continuity of the metric coefficients there is a constant $C$ such that every coordinate
component of every future-directed timelike vector $v$ at a point of $V$ is at most $C\,dT(v)$ in
absolute value. Let $\mu$ be a smooth function with compact support in $V$. Then
$|d\mu(v)|\le C'dT(v)$ for every future-directed timelike $v$, with $C'$ depending on $\mu$, and
therefore $|\mu(\gamma(s))-\mu(\gamma(s'))|\le C'|T(\gamma(s))-T(\gamma(s'))|$ for all $s,s'$.
Hence $\mu\circ\gamma$ converges; as $q$ is a cluster point the limit is $\mu(q)$. Applying this
to functions $\mu$ equal to $1$ at $q$ with supports in arbitrarily small neighbourhoods of $q$
shows $\gamma(s)\to q$.
\end{proof}

\begin{theorem}\label{thm:cauchy}
Every inextendible timelike curve in $(\cM,g)$ meets $\Sigma_0$ exactly once. Moreover $\Sigma_0$
is a compact embedded spacelike hypersurface diffeomorphic to $\Sigma$.
\end{theorem}

\begin{proof}
Let $\gamma$ be inextendible and timelike; after a reparametrisation its domain is $\R$. As
$T\circ\gamma$ is continuous and strictly
increasing, it has at most one zero, and it has one unless it is negative everywhere or positive
everywhere.

If $T\circ\gamma<0$ everywhere, then $\gamma([0,\infty))$ lies in the compact set
$\{T(\gamma(0))\le T\le0\}$, and Lemma~\ref{lem:notrap} gives a limit as $s\to\infty$,
contradicting inextendibility.

Suppose $T\circ\gamma>0$ everywhere. If $T(\gamma(s_0))<\delta$ for some $s_0$, then
$\gamma((-\infty,s_0])$ lies in the compact set $\{0\le T\le T(\gamma(s_0))\}$ and
Lemma~\ref{lem:notrap} gives a limit as $s\to-\infty$. Otherwise $T\circ\gamma\ge\delta$
everywhere, so $\gamma$ lies in the cone and $|X\circ\gamma|<1-T\circ\gamma<1$ everywhere.
Then~\eqref{eq:lip} applies on every interval and shows, for $s\le0$,
\[
 T(\gamma(s))+|X(\gamma(s))|\le c:=T(\gamma(0))+|X(\gamma(0))|<1 ,
\]
so that $\gamma((-\infty,0])\subset K_c$ and Lemma~\ref{lem:notrap} again gives a limit as
$s\to-\infty$. Both cases contradict inextendibility.

Finally $\Sigma_0$ is the image of the embedding $p\mapsto(0,p)$ of $\Sigma$; its tangent vectors
have $dT=0$, on which $g$ is positive definite by~\eqref{eq:metric} and
Proposition~\ref{prop:regimes}(3).
\end{proof}

\begin{remark}\label{rem:causal}
Lemma~\ref{lem:clock} holds with non-strict inequalities for future-directed causal vectors, and
$dT(v)>0$ still holds for them when $v\ne0$. The proofs of Lemma~\ref{lem:notrap} and
Theorem~\ref{thm:cauchy} then go through unchanged for causal curves. So $\Sigma_0$ is also met
exactly once by every inextendible causal curve, and $(\cM,g)$ is globally hyperbolic with Cauchy
surface $\Sigma_0$ in the sense of~\cite{Wald,HE}. This variant is not part of the formal
statements.
\end{remark}

\section{Unbounded length}\label{sec:length}

\begin{theorem}\label{thm:length}
Let $p_0\in\Sigma$ be a point with $h=0$, so that $X(p_0)=0$, and let $\gamma_0(T)=(T,p_0)$ for
$0\le T<1$. Then $\gamma_0$ is a future-directed timelike curve in $\cM$ of infinite length. For
$0<\nu\le\tfrac14$ its segment over $[1-2\nu,\,1-\nu]$ has length at least
$e^{-a_*}/(4\nu)$.
\end{theorem}

\begin{proof}
The curve lies in the cone, and its velocity is $\partial_T$. By
Proposition~\ref{prop:regimes}(1) and $A(0)=0$,
\[
 -g(\partial_T,\partial_T)=e^{2(a^\circ(T,0)-a_*)}=e^{-2a_*}(1-T)^{-2\cdot10^8}.
\]
On $[1-2\nu,1-\nu]$ we have $1-T\le2\nu\le\tfrac12$, hence
$(1-T)^{-10^8}\ge(2\nu)^{-2}$, and the segment has length at least
$\nu\,e^{-a_*}(2\nu)^{-2}$. This tends to infinity as $\nu\to0$.
\end{proof}

Theorem~\ref{thm:main} follows from Proposition~\ref{prop:energy}, Theorem~\ref{thm:cauchy} and
Theorem~\ref{thm:length}.

\section{Remarks on the examples}\label{sec:remarks}

\begin{remark}[a geodesic]
Near $\gamma_0$ the metric is that of Proposition~\ref{prop:regimes}(1), which is invariant under
$X\mapsto-X$, $y\mapsto2y_0-y$ and $z\mapsto2z_0-z$, because $A$ and $r^2$ are even in $X$. The
curve $\gamma_0$ is the common fixed-point set of these local isometries, hence a geodesic. So the
examples contain a freely falling observer who lives for ever. This observation is not part of the
formal statements.
\end{remark}

\begin{remark}[extendibility]\label{rem:extend}
The spacetime $(\cM,g)$ is extendible. For instance, the formula of
Proposition~\ref{prop:regimes}(1) defines a smooth Lorentzian metric on the region $0<T<1$,
$|X|<1.004\,(1-T)$, which is larger than the cone; by Lemma~\ref{lem:cone} condition \C{} holds
there as well, and the argument of Theorem~\ref{thm:cauchy} applies to the enlarged spacetime with
$1.004\,(1-T)$ in place of $1-T$. So $(\cM,g)$ is not even maximal among globally hyperbolic
spacetimes with Cauchy surface $\Sigma_0$ that satisfy the two conditions. We have not tried to
determine how far the examples can be extended, in particular how the regions near the axes can
be continued beyond the slab, and we do not know whether there is an \emph{inextendible}
spacetime, or one that is maximal in the sense just mentioned, with the properties of
Theorem~\ref{thm:main}. Two things are robust. An extension contains $\cM$ isometrically, hence
contains $\gamma_0$ with its infinite length. And by~\eqref{eq:lip} a timelike curve followed into
the past from a point of the cone stays in the cone until it reaches the part $|X|<1$ of
$\Sigma_0$, so what happens to the rest of the initial surface in an extension does not affect the
observer $\gamma_0$. Burnett's statement does not ask for inextendibility: he explains
in~\cite[Section~I]{Bur93} that he poses the question as one about the lengths of timelike curves
so as not to have to impose conditions ensuring that a maximal hypersurface develops, and he gives
the past of a slice of a closed Friedmann model, which can be continued to the future, as an
example of a spacetime satisfying his energy conditions. The examples of~\cite{Maeda1,Maeda2} that
give the lower bound on the constant in the spherically symmetric theorem are also described
there as extendible.
\end{remark}

\begin{remark}[maximal examples]\label{rem:maximal}
The following outline indicates that there are also examples which cannot be enlarged. It is not
part of the formal statements and has not been checked beyond what is written here. Consider the
spacetimes $(N,h)$ that contain $(\cM,g)$ as an open subset with $h|_{\cM}=g$, in which $\Sigma_0$
is a Cauchy surface, and which satisfy the two conditions of Definition~\ref{def:energy}; to have
a set, take the underlying sets inside a fixed set of large cardinality. Order them by inclusion
as open subsets with restriction of the metric and of the time orientation. The union of a chain
is again such a spacetime: it is Hausdorff because two points lie in a common member, it is second
countable by a theorem of Geroch~\cite[Appendix]{Geroch}, the future cones of the members fit
together to a continuous choice of future cones (and a smooth orienting vector field then exists
by a partition of unity), the two conditions are pointwise, and $\Sigma_0$ is a Cauchy
surface of the union, because a timelike curve meeting $\Sigma_0$ twice would do so inside one
member, and because each connected piece of an inextendible timelike curve inside one member is
inextendible in that member. By Zorn's lemma there is a maximal element $(N^*,h^*)$. It contains
$\gamma_0$, so it has timelike curves of infinite length, and any proper extension of it either
violates one of the two conditions or no longer has $\Sigma_0$ as a Cauchy surface. Such a
spacetime is not unique, and it may still be extendible in the wider sense, so this does not
settle the question raised in Remark~\ref{rem:extend}.
\end{remark}

\begin{remark}[the stress tensor]
No matter model is used. In the cone, by~\eqref{eq:rho} and Lemma~\ref{lem:cone},
$p_1/\rho\ge1-2M/\sqrt{U_+U_-}>1-10^{-5}$, while $p_2,p_3$ are smaller than $\rho$ by a factor of
more than a hundred: the pressure along the meridian is almost as large as the energy density.
This satisfies Burnett's two conditions, which allow any $0\le p_i\le\rho$, but it is far from
dust, radiation or a scalar field. The companion statement of Section~\ref{sec:second} suggests
that for a massless scalar field with the same symmetry the conclusion of the conjecture holds.
\end{remark}

\begin{remark}[the constants]
The numbers $10^8$, $10^4$, $100$, $11000$, $50$, $1250$ and the coefficients of $A$ were chosen
to make the inequalities hold with wide margins and to make $P/\lambda^2$ constant; no attempt was
made to find small or natural values. The exact recomputation of Section~\ref{sec:recompute}
certifies the sharper bound $U(\pm1)\ge1.002\cdot10^{10}\lambda^2$ for $|r|\le1.01$.
\end{remark}

\section{The formalisation}\label{sec:lean}

\subsection{What was checked, and how}

The ancillary files contain a Lean~4~\cite{Lean} project (Lean 4.36.0, with
Mathlib~\cite{Mathlib} at the tag v4.36.0) whose
statements are built on the definitions of Lorentzian geometry of the ATLAS library of Meta
Platforms~\cite{ATLAS}, used unchanged at a fixed commit. The files of that library are not
redistributed with this paper (see the section on ancillary files). The project has three kinds of files.

\emph{Frozen files} were written before any proof and were not changed afterwards:
\lean{Burnett/Defs.lean} (the Einstein tensor, the two conditions, the length of a curve),
\lean{Burnett/Core.lean} and \lean{Burnett/Statement.lean} (nine target statements), three files
\lean{Burnett/Check1.lean}--\lean{Check3.lean} which restate each target as a theorem to be
proved and print its axioms, the library files, the checking scripts, the brief given to the
proving system, and the text of the second construction (Section~\ref{sec:second}). Their SHA-256
hashes are listed in \lean{tools/FROZEN.sha256.txt}.

\emph{Proof files} (\lean{Burnett/Proof1.lean}--\lean{Proof3.lean} and the 73 files, about 6300
lines, under \lean{Burnett/Proofs/}) were produced by an AI system in a single run of about
eighty-four minutes, which ended on 31 December 2026 (UTC).

\emph{The gate} (\lean{tools/verify.py}) passes when: the frozen files have the recorded hashes;
the library packages are at the pinned revisions with no tracked file changed; no proof file
contains any of a list of forbidden words (\lean{sorry}, \lean{axiom}, \lean{native\_decide},
\lean{unsafe}, \lean{macro}, \lean{notation} and others, comments included); the check modules
compile from a clean build directory; and \lean{\#print axioms} reports, for each target, a
subset of \lean{propext}, \lean{Classical.choice}, \lean{Quot.sound}. The gate passed for all nine
targets at the end of the run and again in a rerun by a second AI system, which also compared the
frozen files with a copy of the hashes kept outside the project folder. It passed once more on the
project as restored from the ancillary files of this paper and completed with the third-party
files, each checked against its recorded hash.

The trusted base is therefore the Lean kernel and compiler at that version, Mathlib, the
ATLAS definitions at that commit, and the three axioms named, which are the standard axioms of Lean's classical
mathematics. No independent proof checker was run.

\subsection{The definitions}

Table~\ref{tab:defs} gives the mathematical meaning of the definitions that occur in the two main
targets. The first group belongs to ATLAS; the second was written for this project.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{0.31\textwidth}p{0.64\textwidth}@{}}
\hline
Lean name & Meaning\\
\hline
\lean{Lorentzian.Spacetime} & A smooth symmetric bilinear form of Lorentzian signature, a smooth
torsion-free connection compatible with it, and a smooth timelike vector field fixing the time
orientation.\\
\lean{IsFutureTimelike} & $g(v,v)<0$ and $g(v,\partial)<0$ for the orienting field $\partial$.\\
\lean{IsFutureTimelikeCurve} & A continuous map $\R\to M$ with a set of break points finite on
every compact interval, smooth with future-directed timelike velocity on each closed interval free
of interior breaks (one-sided velocities at the ends).\\
\lean{IsInextendibleCurve} & The curve has no limit in $M$ as the parameter tends to $+\infty$ and
none as it tends to $-\infty$.\\
\lean{IsCauchyHypersurface} & Every inextendible future-directed timelike curve takes a value in
the set for exactly one parameter (Definition~\ref{def:cauchy}).\\
\lean{IsSpacelikeImmersion} & A smooth map with injective differential whose non-zero tangent
vectors have positive square.\\
\lean{ricci} & The trace of $z\mapsto R(z,v)w$ for the curvature of Section~\ref{sec:conv}.\\
\hline
\lean{IsLorentzFrame} & Four tangent vectors with Gram matrix $\mathrm{diag}(-1,1,1,1)$.\\
\lean{einsteinIn} & $\Ric(v,w)-\tfrac12R\,g(v,w)$, the scalar curvature $R$ being the trace of
$\Ric$ in a given Lorentz frame.\\
\lean{DominantEnergy} & At every point a Lorentz frame exists, and in every Lorentz frame
$G(t,u)\ge0$ for all future-directed timelike $t,u$.\\
\lean{NonNegativePressures} & The same with $G(v,v)\ge0$ for all $v$ with $g(v,v)>0$.\\
\lean{properTime} & $\int_a^b\sqrt{-g(\gamma',\gamma')}$, with the velocity taken within $[a,b]$.\\
\lean{ArbitrarilyLong}\allowbreak\lean{TimelikeCurves} & For every real $L$ there are $a<b$ and a curve, smooth on
$[a,b]$ with future-directed timelike velocity there, of length greater than $L$.\\
\lean{S3}, \lean{S1}, \lean{S2} & The unit spheres in $\R^4$, $\R^2$, $\R^3$ with Mathlib's smooth
structure.\\
\hline
\end{tabular}
\caption{Definitions used by the main targets.}\label{tab:defs}
\end{table}

\subsection{The targets}

The statement \lean{Target\_S3} asserts the existence of: a real normed space $E$ of dimension
four and a boundaryless model on it; a topological space $M$ with a smooth manifold structure on
that model which is Hausdorff, second countable and connected; a \lean{Spacetime} structure $S$ on
$M$; and a map $\iota:S^3\to M$, such that $\iota$ is an injective spacelike immersion, the range
of $\iota$ is a Cauchy hypersurface, and $S$ satisfies \lean{DominantEnergy},
\lean{NonNegativePressures} and \lean{ArbitrarilyLongTimelikeCurves}. The statement
\lean{Target\_S1xS2} is the same with $S^1\times S^2$ and the product smooth structure. These are
the formal counterparts of Theorem~\ref{thm:main}.

The other seven targets are auxiliary. Table~\ref{tab:targets} lists all nine.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{0.29\textwidth}p{0.66\textwidth}@{}}
\hline
Target & Content\\
\hline
\lean{Target\_ineq1}, \lean{Target\_ineq2} & Condition \C{} for the two explicit branches of the
profile of the second construction (Section~\ref{sec:second}).\\
\lean{Target\_algebra} & \C{} implies the two inequalities of Definition~\ref{def:energy}, in
null-frame components (Lemma~\ref{lem:algebra}, non-strict form).\\
\lean{Calib\_minkowski} & ATLAS's Minkowski space satisfies both conditions and has arbitrarily
long timelike curves.\\
\lean{Calib\_negativePressure} & A spacetime with metric $e^{2x_0}\eta$ exists, satisfies
\lean{DominantEnergy} and violates \lean{NonNegativePressures}.\\
\lean{Calib\_energyViolation} & A spacetime with metric $e^{-x_0^2}\eta$ exists and violates
\lean{DominantEnergy}.\\
\lean{Target\_curvature} & For the interior metric of the second construction with arbitrary
smooth profiles, a spacetime structure exists, and for every such structure the Einstein tensor
has the components of Proposition~\ref{prop:einstein}, in every Lorentz frame.\\
\lean{Target\_S3}, \lean{Target\_S1xS2} & As described above.\\
\hline
\end{tabular}
\caption{The nine frozen targets. All nine passed the gate.}\label{tab:targets}
\end{table}

The three calibration targets were included to test the frozen definitions: they fail if the sign
of the curvature, the trace in the scalar curvature, or the direction of an inequality were
wrong, since $e^{2x_0}\eta$ has $G=\mathrm{diag}(3,-1,-1,-1)$ and $e^{-x_0^2}\eta$ has
$G=\mathrm{diag}(0,2,2,2)$ on $x_0=0$ in the coordinate frame.

\subsection{Correspondence with Sections \ref{sec:toric}--\ref{sec:length}}

The Lean proof of the two main targets follows the construction of this paper; the paper was
written from it. The functions $\theta,\sigma$ are \lean{cut}, \lean{sat}
(\lean{Proofs/Global/Cut.lean}); $f$, $B$ and $2\Lambda$ are the fields of the structure
\lean{Radius}, whose existence is \lean{Radius.exists\_radius}; the quantities
\eqref{eq:U}--\eqref{eq:J} are \lean{Data.U}, \lean{Data.M}, \lean{Data.P}, \lean{Data.J}
(\lean{Global/Jet.lean}), and Lemma~\ref{lem:bound} is \lean{Data.of\_bound}. Lemma~\ref{lem:cone}
corresponds to \lean{Cone.M\_eq}, \lean{P\_eq}, \lean{J\_eq}, \lean{U\_bound}, \lean{good\_wide};
Lemma~\ref{lem:slice} to \lean{Collar.Match} and \lean{Match.good}; Lemma~\ref{lem:caps} to
\lean{Cap.disk\_good} and \lean{Cap.cylinder\_good}; Lemma~\ref{lem:uniform} to
\lean{Band.uniform}. The manifold and its charts are built in \lean{Proofs/Orbit/}
(\lean{Surface.charts}, \lean{Three.model}, \lean{Product.model}); the metric, the connection
given by the coordinate Christoffel symbols, and the identification of ATLAS's Ricci tensor with
the coordinate formula are in \lean{Proofs/Atlas/} (\lean{Patches.space}, \lean{Patches.ricci},
\lean{Patches.dominant}, \lean{Patches.pressures}). Lemma~\ref{lem:clock} and~\eqref{eq:lip} are
\lean{Clock.strict} and \lean{Clock.radial}, Lemma~\ref{lem:notrap} is \lean{Clock.no\_trap},
Theorem~\ref{thm:cauchy} is \lean{Region.cauchy}, and Theorem~\ref{thm:length} is
\lean{Patches.long}. The file \lean{Proofs/Atlas/Frame.lean} consists of two excerpts
(coordinate-frame lemmas), taken unchanged, of a file of an unmerged pull request to ATLAS (number
35794), and carries the copyright notice of that library; it is not redistributed with this paper.

Two points where the paper and the Lean proof differ in presentation: the paper deduces the
energy conditions from the diagonal form of Lemma~\ref{lem:frame}, the Lean proof from the
null-frame inequality; and the paper treats $\cM$ as an open subset of $\R\times\Sigma$ with the
product smooth structure, while the Lean proof equips the same set with an explicit atlas and
proves that $\iota$ and the projection to $\Sigma$ are smooth for it.

\subsection{Differences between Burnett's wording and the formal statements}\label{sec:mismatch}

We compared the text of~\cite{Bur93,Bur95} with the frozen files and found the following
differences. None of them, in our reading, weakens the conclusion, but that reading is an AI
judgment (Section~\ref{sec:limits}).

\begin{enumerate}
\item \emph{Cauchy surface.} Burnett follows~\cite{Wald}, where a Cauchy surface is a closed
achronal set whose domain of dependence is the whole spacetime. The formal statements use
Definition~\ref{def:cauchy}, with timelike curves that are piecewise smooth and parametrised by
$\R$. The two notions agree by~\cite[Lemma~14.29]{ONeill}; this equivalence is cited, not
formalised. Remark~\ref{rem:causal} gives a direct argument for the examples.
\item \emph{The surface.} The formal statements ask for more than a Cauchy surface homeomorphic to
$S^3$ or $S^1\times S^2$: it must be the image of an injective smooth spacelike immersion of the
standard sphere or product.
\item \emph{Dominant energy.} In~\cite{Bur95} the vectors $t,u$ range over future-directed
vectors, in~\cite{Bur93} over future-directed timelike vectors; the formal definition uses
future-directed timelike vectors. These agree by continuity; the continuity argument is not
formalised.
\item \emph{Regularity.} Burnett takes metrics to be $C^2$. The examples are smooth.
\item \emph{Spacetime.} The formal statements require a connected, Hausdorff, second countable
manifold without boundary, with a time orientation given by a global timelike vector field, and a
connection that is torsion-free and metric. These are standard assumptions, and an example that
satisfies them is in particular an example in any wider class.
\item \emph{Timelike curves.} The formal statement of unbounded length uses smooth segments, which
are timelike curves in every convention.
\item \emph{Extendibility.} Neither Burnett's statement nor the formal one requires the spacetime
to be inextendible or maximal; see Remark~\ref{rem:extend}.
\item \emph{Einstein tensor.} It is defined without a cosmological term, with the scalar curvature
computed in a Lorentz frame; the conventions are tested by the calibration targets.
\end{enumerate}

\subsection{What the formal statements do not cover}

The formal statements assert existence only. They do not mention the particular metric of
Section~\ref{sec:construction}, its Killing fields, the strictness of the inequalities, the
geodesic of Section~\ref{sec:remarks}, global hyperbolicity in the sense of causal curves,
extendibility, or the maximal examples of Remark~\ref{rem:maximal}; these are established, if at all, only by the arguments in this paper. They do not
cover the second construction beyond the three targets named in Table~\ref{tab:targets}.

\subsection{Independent recomputation}\label{sec:recompute}

The ancillary file \lean{checks/check\_formulas.py} (Python, standard library only) recomputes the
formulas of this paper without reference to the Lean files. It computes the Einstein tensor
of~\eqref{eq:metric} from the coordinate formula for the Riemann tensor and compares it with
Proposition~\ref{prop:einstein} at 200 random rational two-jets, exactly; verifies the closed
forms of Lemma~\ref{lem:cone} exactly at 1015 points and certifies its bounds on $|r|\le1.01$ by
subdividing the interval and using an explicit bound on the derivative, in exact arithmetic;
verifies the identities of Lemma~\ref{lem:slice} exactly for 400 random values of
$(\theta,\theta',\theta'',\sigma)$, starting from the definition~\eqref{eq:blend} rather than
from the derivative formulas in the proof; verifies Lemma~\ref{lem:caps} exactly in 400 cases,
including the values $G(\partial_T,\partial_T)=3\eta^2+\kappa$ and
$G(\partial_X,\partial_X)=5000-\eta^2$ that it implies; and tests
Lemma~\ref{lem:algebra} on 20000 random samples. All tests pass. This is a check of the formulas
written in this paper, by the AI system that wrote the paper; it is not a proof and not a
substitute for a reader.

\section{A second construction}\label{sec:second}

The counterexample was first found in a different form, by an earlier AI research run, and the
formal targets were written with that form in mind. It is reproduced in the ancillary file
\lean{reference/M-NO.md}. We describe it briefly, because its status is different.

The interior uses coordinates $(t,x,y,z)$ and the metric~\eqref{eq:metric} with
\[
 a=t+c(x)-\tfrac38Z,\qquad Z=kt+z_0(x),\qquad d=\delta't+d_0(x),
\]
where $k=10^{-4}$, $\delta'=10^{-3}$, and $c,z_0,d_0$ are even functions given through explicit
piecewise profiles in $kx$ (affine on $0\le kx\le1$, exponential beyond, smoothed at the join).
The Einstein tensor has the form of Proposition~\ref{prop:einstein}, and \C{} is verified on each
branch. The central observer $x=0$ has proper time $\int_0^\infty e^{(1-3k/8)t}\,dt=\infty$. A
change to exponential null coordinates $u=e^{-\omega(t+x)}$, $v=e^{-\omega(t-x)}$ with
$\omega=5\cdot10^{-7}$ maps the interior to a cone $|X|<-T$, $T<0$, and the metric is shown to
extend smoothly, with \C{}, across the null sides $u=0$ and $v=0$. On an initial slice the data
are then continued outward and closed off by caps through the constraint equations: the energy
density and current are controlled by a ramp in the radial expansion, and the remaining spatial
stresses are prescribed through the second time derivative of the spatial metric. The spacetime
is again a thin slab around the initial slice together with the cone.

Compared with the construction of Sections~\ref{sec:construction}--\ref{sec:length}, this one has
moderate constants and a transparent interior, but its completion is less explicit: it relies on
a smoothing of the profile, on limits at the null sides and on a general argument for prescribing
stresses, with several choices fixed by compactness.

\emph{Status.} This construction was examined by two panels of six AI referees each, which found
no error, by two numerical programs written independently by referees (18700 sample points and
21984 tensor evaluations respectively), and by a further independent numerical recomputation of
the interior, the edge chart and their agreement by another AI system. Three of the frozen Lean targets concern it:
\lean{Target\_curvature} (the five components of the Einstein tensor of its interior, for
arbitrary smooth profiles), \lean{Target\_ineq1} and \lean{Target\_ineq2} (condition \C{} on the
two unsmoothed branches). Its smoothing, its continuation across the null sides, its compact
completion and its Cauchy property are \emph{not} machine-checked. It should be regarded as an
AI-refereed argument, not as a verified one. The two constructions are independent in the sense
that neither proof uses the other.

The same run produced a companion statement in the opposite direction: for a metric with
$\Ric=d\psi\otimes d\psi$, $\Box\psi=0$ (a massless scalar field), a two-torus of symmetries
preserving $\psi$ and Cauchy surface $S^3$ or $S^1\times S^2$, the lengths of timelike curves are
bounded. That argument was examined by one panel of AI referees and is not presented or relied on
here.

\section{Limits}\label{sec:limits}

We collect the limits of what is established.

\begin{enumerate}
\item No person has read the Lean proofs, the frozen statements, or the mathematical arguments of
this paper for correctness.
\item The machine check establishes the formal statements as written. Whether they faithfully
render Burnett's conjecture has been judged by the AI system that wrote them and by the AI system
that proved them (which audited the definitions before starting), and by no one else.
Section~\ref{sec:mismatch} lists the differences we know of.
\item The notion of Cauchy surface in the formal statements is the timelike-curve formulation of
the ATLAS library; its equivalence with the usual one is a textbook lemma that is not formalised.
\item The examples are extendible, and no matter model is involved
(Remarks~\ref{rem:extend} and~\ref{rem:maximal}). Whether an inextendible counterexample exists
is open.
\item The constants $\Lambda$ and $\delta$ are obtained by compactness and are not explicit.
\item The correctness of the Lean kernel, of Mathlib and of the ATLAS definitions is
assumed. The ATLAS definitions are recent and, as far as we know, have not been used before in a
result of this kind.
\item The literature search (arXiv, Hexagon, Zenodo, GitHub and general web search, 30 and 31 December 2026) found no earlier counterexample to, or proof of, Burnett's statement outside
spherical symmetry. It was carried out by AI systems and is not exhaustive.
\end{enumerate}

\section*{Statement on the use of AI}

The results of this paper were found and checked by AI systems working under the author's
direction. The second construction (Section~\ref{sec:second}) was found, and refereed, by an
automated multi-agent run of the AI system GPT-6.3 Astra (OpenAI), at its ``Ultra'' setting. The
formal statements and the checking gate were written
by Claude (Anthropic), which also recomputed the second construction numerically and reran the
gate. The Lean proofs, including the construction presented in
Sections~\ref{sec:construction}--\ref{sec:length}, were produced by OpenAI's Codex command-line
agent (version 0.180.0) with the model \lean{gpt-6.3-astra}. This manuscript, the literature
search and the recomputation of Section~\ref{sec:recompute} were produced by Claude (model
Claude Fable~5.2). The author
directed the work and takes responsibility for the decision to make it public, but has not
verified the mathematics independently.

\section*{Ancillary files}

The Lean project has 116 files. The folder \lean{anc/} contains the 91 of them that were written
for this paper: \lean{Burnett/} (all but one file), \lean{tools/}, the files \lean{lakefile.toml},
\lean{lake-manifest.json} and \lean{lean-toolchain}, the brief that fixed the targets,
\lean{BRIEF.md}, and the second construction, \lean{reference/M-NO.md}. Because the preprint
server accepts at most 99 files in a submission, these files are stored end to end in the text
files \lean{packed/part-*.txt}, from which the program \lean{unpack.py} restores them byte for
byte, checking every file against its SHA-256. The frozen files among them (except a three-line
note on the origin of the library files), the list of frozen hashes, the files \lean{Burnett/Proof1.lean}--\lean{Proof3.lean} and two of the files of
\lean{Burnett/Proofs/} named in Section~\ref{sec:lean} are present as ordinary files as well.

The other 25 files are third-party material, carrying the copyright notice of Meta Platforms,
Inc.\ and affiliates, and are not redistributed here: 24 files of the ATLAS library~\cite{ATLAS}
(22 Lean files, its licence and its notice) and the file \lean{Burnett/Proofs/Atlas/Frame.lean},
which is made of excerpts of the pull request cited there. They are available from the public
repository of the library, under its own licence. The program \lean{fetch\_third\_party.py} obtains them at the two fixed commits,
checks each against the SHA-256 recorded in \lean{THIRD-PARTY.json}, and assembles
\lean{Frame.lean}; the hashes of the 24 library files are also among the frozen hashes, which the
gate checks. Should that repository or the pull request become unavailable, the check could not be
rerun from the ancillary files alone. The folder also contains the recomputation script with its
output, in \lean{checks/}.

\end{document}